%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}

\hypersetup{pdftitle={A local quadratic bound for the planar centering gap},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\PaperTitle{A local quadratic bound\\for the planar centering gap}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{5 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $V(K)$ be the vertex index of an origin-symmetric planar convex body, and
let $W(K)$ restrict the enclosing polygons to genuine origin-symmetric quadrilaterals. Conditional on the stated earlier hexagon minimum, pentagon
bound and complete quadrilateral equality classification, we prove
\[
 0\leq W(K)-V(K)\leq C\bigl(d_{\mathrm{BM}}(K,H)-1\bigr)^2
\]
whenever $K$ is sufficiently close to the affine-regular hexagon $H$.
The constants are uniform over all such bodies, without bounds on face count,
boundary regularity or relative perturbation scales. The proof localizes
actual unrestricted minima, averages bounded corner-support terms and the
true long-edge gauge at the same actual radial sum, and constructs a matching
centered enclosure with a uniform quadratic repair to full containment.
No effective constant, radius or sharp coefficient is asserted.
\end{abstract}
\PaperAssuranceStatus{The main result is a provisional candidate theorem,
conditional on the two stated earlier hexagon results. A written argument,
adversarial AI reviews of a precursor proof note and the manuscript, and
selected finite calculations support the proof; the calculations do not mechanically verify its continuous steps or
imported premises. Further qualified human or appropriate mechanical examination
of the load-bearing arguments is needed before treating the result as
established. No qualified human mathematical examination or formal proof
verification of this theorem is documented.}
\input{math.tex}
\input{assurance.tex}

\input{bibliography.tex}
\end{document}

%% file: math.tex
\providecommand{\NK}{N_K}
\providecommand{\HH}{H}
\providecommand{\Cstar}{C_*}
\providecommand{\TT}{T}

\section{Introduction}
The vertex index of an origin-symmetric convex body measures the cost of
enclosing it by finitely many points, with each point charged its gauge in
the body. Bezdek and Litvak introduced this affine invariant and proved the
planar bounds $4\leq V(K)\leq6$~\cite[Theorem~4.1(ii)]{BL}. Here we compare
the unrestricted index $V(K)$ with the index $W(K)$ obtained by allowing
only origin-symmetric quadrilaterals. Their difference is the
\emph{centering gap}. It measures the possible saving from using an
enclosure with no prescribed center or number of vertices.

Our reference body is the affine-regular hexagon
\[
 \HH=\operatorname{conv}\{\pm e_1,\pm e_2,\pm v\},
 \qquad e_1=(1,0),\quad e_2=(0,1),\quad v=(1,1).
\]
Its unrestricted minimum agrees with its centered-quadrilateral minimum,
but it has an entire interval of noncentral minimum quadrilaterals. The
hexagon value, pentagon bound and complete quadrilateral equality
classification are the two conditional inputs stated in
Section~\ref{sec:statement}. Our result is a local quadratic upper bound
for the centering gap of \emph{every} origin-symmetric planar convex body
near~$\HH$ in linear Banach--Mazur distance. There is no restriction on
the number of faces, boundary smoothness or relative scales of the
perturbation.

Earlier analyses gave a first-order comparison along octagon paths and
then a uniform quadratic estimate within the class of genuine symmetric
octagons~\cite{NoLinear,Uniform}. The latter estimate includes multiscale
approaches to the hexagon, but its geometric coverage is specific to that
class. A complementary decagon construction separates gauge changes from
containment contacts and obstructs extending the conditional sharp
asymptotic octagonal coefficient $9/64$ of~\cite[Theorem~1.1]{Intrinsic},
under its own stated premises~\cite{Decagon}; it supplies no all-body upper
law. A general nearby body can have arbitrarily many supporting contacts or
a curved boundary. The argument here uses bounded portions of
the actual body near the hexagon corners, together with convexity of its
actual gauge, to avoid any finite list of perturbed contacts.

\paragraph{Relation to earlier work.}
The triangle exclusion, compactness localization, nonnegative radial
baseline, coercivity structure and retention of the radial sum adapt the
earlier octagon analysis~\cite[Lemmas~4.1, 5.1--5.2 and equation~(14)]{Equality}.
The first-order and uniform quadratic octagon results~\cite{NoLinear,Uniform}
are immediate predecessors; a centered comparison at the same radial sum
also appears in~\cite[Lemma~3.1]{Intrinsic}.
Here these ingredients are reworked for arbitrary origin-symmetric planar
bodies using bounded actual corner caps, convexity of the true gauge and
exposure for the final normals to prove full-body containment. The earlier
perturbation results are methodological antecedents, not additional
hypotheses of Theorem~\ref{thm:main}.

The main obstacle is comparing an unrestricted minimum with a centered
enclosure at the correct radial scale. Compactness first puts every actual
minimum near the complete hexagon equality family. An elementary
coercivity estimate then makes its transverse errors $O(h)$, where
$\HH\subset K\subset(1+h)\HH$, while its radial sum may still move by
$O(\sqrt h)$. We retain that actual radial sum. Necessary corner
inequalities and two convexity comparisons give a common lower cost at
this sum. A centered quadrilateral realizes the same cost to $O(h^2)$.
Finally, an outward displacement of order $h^2$ repairs all its side
inequalities; uniform exposure for the final normals upgrades the cap
inequalities to containment of the whole body.

The intended reader is familiar with convex gauges, support functions,
linear Banach--Mazur distance, elementary planar determinants and
compactness. The analytic proof below includes the localization, the
uniform estimates and the full-containment step. The two imported hexagon
results remain explicit hypotheses; their earlier proofs are not
re-certified here.

\section{Definitions, imported hypotheses and main result}
\label{sec:statement}
Throughout, a convex body is compact and convex with nonempty interior,
and origin symmetry means $K=-K$. Its gauge is
\[
 \NK(x)=\inf\{t>0:x\in tK\}.
\]
If a polygon $P$ encloses~$K$, define its cost using its distinct actual
extreme vertices:
\[
 c_K(P)=\sum_{p\in\operatorname{vert}P}\NK(p),\qquad
 V(K)=\inf_{P\supset K}c_K(P).
\]
The infimum defining $V$ is over all finite enclosing polygons. A genuine
origin-centered quadrilateral means an origin-symmetric polygon
$P=\operatorname{conv}\{p,q,-p,-q\}$ with $p,q$ linearly independent;
equivalently, $P=-P$ has four distinct extreme vertices. Define
\[
 W(K)=\inf\{c_K(P):P\supset K,
       \ P\text{ is a genuine origin-centered quadrilateral}\}.
\]
Thus a repeated or redundant point is never an extra charged vertex, and
a degenerate quadrilateral is not admissible for~$W$. Both indices are
invariant under invertible linear maps, and $V(K)\leq W(K)$.

Put
\[
 \TT=1+\sqrt2,\qquad \Cstar=3+2\sqrt2,
 \qquad N_{\HH}(x,y)=\max\{|x|,|y|,|x-y|\}.
\]
We use the untranslated linear distance parameter
\begin{equation}\label{eq:distance}
 \delta(K)=\inf\{\lambda-1:\lambda\geq1,
    \ \HH\subset AK\subset\lambda\HH,
    \ A\text{ invertible and linear}\}.
\end{equation}
This is the usual linear Banach--Mazur distance from~$K$ to~$\HH$, minus
one. No translations occur in its definition.

The imported hypotheses are exactly the following.
\begin{description}
\item[\textup{(H1)}] $V(\HH)=W(\HH)=\Cstar$, and every genuine pentagon
enclosing~$\HH$ has cost at least~$6$. The source is
\cite[Theorem~1.1 and Section~5]{Hexagon}, Version~1,
28~October~2026.
\item[\textup{(H2)}] Up to cyclic vertex labels and a linear symmetry
of~$\HH$, every minimum quadrilateral enclosing~$\HH$ is
\begin{equation}\label{eq:equality-family}
 \begin{gathered}
 \overline P(Q,S)=
 \left(
   \left(\frac{\TT}{\TT-1},\frac{S}{\TT-1}\right),
   (0,Q),
   \left(-\frac{\TT}{\TT-1},-\frac{Q}{\TT-1}\right),
   (0,-S)
 \right),
 \\
 Q,S\geq1,\quad Q+S=\TT.
 \end{gathered}
\end{equation}
Three images $R^j$, $j=0,1,2$, suffice, where
$R(x,y)=(x-y,x)$. The source is
\cite[Lemma~3.1]{Equality}, Version~1, 31~October~2026.
\end{description}
These are the only non-elementary imported mathematical premises. In
particular, no special local lower estimate from a perturbed polygon
family is assumed, and no octagon perturbation theorem is being applied
to general bodies. Hypothesis~\textup{(H1)} uses the corrected hexagon value
proposed in~\cite{Hexagon}, rather than the value~$6$ asserted for affine-regular
hexagons in the abstract and Remark~2 after Theorem~4.1 of~\cite{BL}.

\begin{theorem}\label{thm:main}
Assume \textup{(H1)} and \textup{(H2)}. There exist constants $C<\infty$
and $\eta>0$ such that every origin-symmetric planar convex body~$K$
with $\delta(K)<\eta$ satisfies
\begin{equation}\label{eq:main}
 0\leq W(K)-V(K)\leq C\delta(K)^2.
\end{equation}
\end{theorem}

The constants are existential. The theorem gives neither an effective
numerical constant or radius nor a sharp coefficient. It does not assert
equality of $V$ and $W$, identify actual optimizers, or restrict the
conclusion to polygonal bodies or to a chosen deformation path.

We prove a uniform normalized form: there are $C_0<\infty$ and $h_0>0$
such that
\begin{equation}\label{eq:sandwich}
 \HH\subset K\subset(1+h)\HH,\qquad 0<h<h_0
 \quad\Longrightarrow\quad W(K)-V(K)\leq C_0h^2.
\end{equation}
All occurrences of $O(h)$ and $O(h^2)$ in this proof have constants
independent of~$K$. Their uniformity comes from fixed compact
neighborhoods of the equality family. The neighborhoods and constants
are chosen in the order specified below.

\section{Localization of actual minimizing polygons}
\label{sec:localization}
\begin{lemma}\label{lem:actual-minimum}
Under \textup{(H1)} and \textup{(H2)}, for all sufficiently small~$h$ in
\eqref{eq:sandwich}, the infimum defining $V(K)$ is attained. Every
attaining polygon is a quadrilateral. Moreover, uniformly over these
bodies, every such quadrilateral lies arbitrarily close to the compact
union of the equality families in \textup{(H2)} as $h\downarrow0$.
\end{lemma}
\begin{proof}
The inclusions give
\begin{equation}\label{eq:gauge-sandwich}
 \frac{N_{\HH}}{1+h}\leq\NK\leq N_{\HH}.
\end{equation}
Enlarging a fixed centered minimum for~$\HH$ gives
\begin{equation}\label{eq:upper-rough}
 V(K)\leq W(K)\leq(1+h)\Cstar<6
\end{equation}
for small~$h$. Every actual vertex~$p$ of an enclosure satisfies
$\NK(p)\geq1$: a point interior to~$K$ is interior to the enclosure.
Hence a polygon with at least six actual vertices costs at least~$6$.

A triangle enclosing an origin-symmetric body also costs at least~$6$.
Indeed, let $p_1,p_2,p_3$ be its vertices and let
$\lambda_1,\lambda_2,\lambda_3>0$ be the barycentric coordinates of the
origin. The point $-p_i/\NK(p_i)$ belongs to~$K$, and its $i$th
barycentric coordinate in the triangle is
$(1+1/\NK(p_i))\lambda_i-1/\NK(p_i)$. Its nonnegativity yields
\[
 \NK(p_i)\geq\frac1{\lambda_i}-1,
 \qquad
 \sum_i\NK(p_i)\geq\sum_i\frac1{\lambda_i}-3\geq6.
\]
An infimizing sequence of cost below~$6$ therefore has four or five
vertices. Its vertices are bounded by the cost and
\eqref{eq:gauge-sandwich}. After fixing their number and cyclic labels,
take a convergent subsequence. Its limiting hull still encloses~$K$.
Continuity of the gauge bounds the cost of that hull by $V(K)$, so the
infimum is attained. In fact no limiting slot can be redundant: its
limiting gauge is at least~$1$, and discarding it would produce an
enclosure of cost strictly below~$V(K)$.

For the uniform localization, suppose $h_n\downarrow0$ and take any
actual minimizers $P_n$ for bodies satisfying the corresponding
sandwiches. Containment of~$\HH$, \textup{(H1)} and
\eqref{eq:gauge-sandwich} give
\[
 \Cstar\leq c_{\HH}(P_n)
       \leq(1+h_n)c_{K_n}(P_n)
       \leq(1+h_n)^2\Cstar.
\]
Pass again to a fixed number of bounded vertex slots. If a slot of the
limit were redundant, deleting it would give an enclosure of~$\HH$ of
cost less than~$\Cstar$, contrary to \textup{(H1)}. The limit is
therefore a genuine minimum enclosure of~$\HH$. It cannot be a triangle,
or a pentagon by \textup{(H1)}, because $\Cstar<6$. It is a
quadrilateral in the equality union of \textup{(H2)}. A sequence outside
any fixed neighborhood of that compact union would contradict this
conclusion. This also excludes five-vertex minimizers for all sufficiently
small~$h$.
\end{proof}

A symmetry of~$\HH$ preserves \eqref{eq:sandwich} and both costs. We may
therefore pull back one of the three orientations and label a localized
minimum cyclically as $(p,q,r,s)$ near the family
\eqref{eq:equality-family}. The next estimate gives the quantitative
information needed from this qualitative localization. It includes the
endpoints $Q=1$ or $S=1$ of the equality interval.

\begin{lemma}[Hexagon coercivity]\label{lem:coercivity}
Let $P=(p,q,r,s)$ be a genuine quadrilateral enclosing~$\HH$, with
counterclockwise labels in a fixed sufficiently small neighborhood of the
selected equality family. Write
\begin{equation}\label{eq:transverse-coordinates}
 q=(\xi,Q_0+\xi/2),\qquad
 s=(\zeta,-S_0+\zeta/2),\qquad
 z_0=Q_0+S_0,\quad \ell_0=z_0-1.
\end{equation}
There are relaxed contact intersections $p^*,r^*$ and nonnegative
numbers $\sigma_p,\sigma_r$ such that
\begin{gather}
 |p-p^*|\leq C\sigma_p,\qquad
 |r-r^*|\leq C\sigma_r,\label{eq:full-slack}\\
 c_{\HH}(P)\geq G(z_0)+\frac{|\xi|+|\zeta|}{4}
                       +\sigma_p+\sigma_r,
 \qquad
 G(z)=z+\frac{2z}{z-1},\label{eq:coercivity}\\
 G(z)-\Cstar=\frac{(z-\TT)^2}{z-1}.
 \label{eq:radial-square}
\end{gather}
The constants are uniform on this neighborhood, including its portions
near the equality endpoints.
\end{lemma}
\begin{proof}
Choose the neighborhood so that $\ell_0$ stays bounded away from zero.
The rays of~$p$ and~$-r$ remain in a compact interior subinterval of the
face from~$e_1$ to~$v$. Thus
\begin{equation}\label{eq:hexagon-cost}
 N_{\HH}(p)=p_x,\quad N_{\HH}(r)=-r_x,\quad
 N_{\HH}(q)+N_{\HH}(s)
     =z_0+\frac{|\xi|+|\zeta|}{2}.
\end{equation}
The necessary side inequalities at $v,-e_1,-v,e_1$ give the two relaxed
intersection systems
\begin{equation}\label{eq:relaxed-systems}
 \begin{aligned}
 M_p p^*&=
 \begin{pmatrix}Q_0-\xi/2\\ S_0-\zeta/2\end{pmatrix},&
 M_p&=
 \begin{pmatrix}
 Q_0-1+\xi/2&1-\xi\\
 S_0-\zeta/2&\zeta-1
 \end{pmatrix},\\
 M_r r^*&=
 \begin{pmatrix}Q_0+\xi/2\\ S_0+\zeta/2\end{pmatrix},&
 M_r&=
 \begin{pmatrix}
 -Q_0-\xi/2&1+\xi\\
 1-S_0+\zeta/2&-1-\zeta
 \end{pmatrix}.
 \end{aligned}
\end{equation}
The corresponding row slacks
$t_p=M_p(p-p^*)$ and $t_r=M_r(r-r^*)$ are componentwise
nonnegative. The objective dual rows are
\begin{equation}\label{eq:positive-dual}
 e_1^{\mathsf T}M_p^{-1}
     =\frac{(1-\zeta,1-\xi)}{-\det M_p},\qquad
 -e_1^{\mathsf T}M_r^{-1}
     =\frac{(1+\zeta,1+\xi)}{\det M_r}.
\end{equation}
At $\xi=\zeta=0$ the determinants are $-\ell_0$ and
$\ell_0$, respectively, and both dual rows are
$(1/\ell_0,1/\ell_0)$. Compactness permits one neighborhood shrink
after which both rows have uniformly positive entries and both inverses
are bounded. This remains true when $Q_0$ or $S_0$ equals~$1$.

Set $\sigma_p=p_x-p_x^*$ and
$\sigma_r=r_x^*-r_x$. Formula~\eqref{eq:positive-dual} expresses each
as a positive row applied to the corresponding nonnegative slack.
Consequently $|t_p|+|t_r|\leq C(\sigma_p+\sigma_r)$, with the
individual bounds as well. Applying the bounded inverses proves
\eqref{eq:full-slack}. This controls complete vertex displacements,
rather than only their horizontal components.

At zero transverse displacement, direct solution of
\eqref{eq:relaxed-systems} gives
\[
 p^*=\left(\frac{z_0}{\ell_0},\frac{S_0}{\ell_0}\right),
 \qquad
 r^*=\left(-\frac{z_0}{\ell_0},-\frac{Q_0}{\ell_0}\right).
\]
The derivatives of their horizontal coordinates are
\begin{align*}
 \partial_\xi p_x^*=\partial_\xi r_x^*
      &=-\frac{Q_0-1/2}{\ell_0^2},&
 \partial_\zeta p_x^*=\partial_\zeta r_x^*
      &=-\frac{S_0-1/2}{\ell_0^2}.
\end{align*}
In particular the first transverse derivatives of $p_x^*-r_x^*$
cancel for every radial sum~$z_0$ in the neighborhood, not merely at
$z_0=\TT$. The rational solutions have bounded second derivatives
there. Hence
\[
 p_x^*-r_x^*=\frac{2z_0}{\ell_0}
                       +O\bigl((|\xi|+|\zeta|)^2\bigr).
\]
Combine this with \eqref{eq:hexagon-cost} and the two slacks. Shrinking
the transverse neighborhood absorbs the quadratic remainder into one
quarter of $|\xi|+|\zeta|$, giving \eqref{eq:coercivity}. The exact
identity \eqref{eq:radial-square} follows from $\TT=1+\sqrt2$.
\end{proof}

\begin{lemma}[Actual radial normalization]\label{lem:radial}
For an actual $V(K)$-minimizer in the selected neighborhood, put
$Q=\NK(q)$, $S=\NK(s)$, $z=Q+S$ and $\ell=z-1$. Then
\begin{equation}\label{eq:actual-radial}
 \begin{aligned}
 q&=Q(e_2+h\alpha),& s&=-S(e_2+h\beta),\\
 p&=\left(\frac z\ell,\frac S\ell\right)+O(h),&
 -r&=\left(\frac z\ell,\frac Q\ell\right)+O(h),
 \end{aligned}
\end{equation}
where $\alpha,\beta$ are uniformly bounded and
$e_2+h\alpha,e_2+h\beta\in\partial K$. Moreover $Q,S\geq1$,
$z-\TT=O(\sqrt h)$, and $Q,S$ remain in a fixed compact
neighborhood of the equality interval.
\end{lemma}
\begin{proof}
For an actual minimum, \eqref{eq:upper-rough} gives
\[
 c_{\HH}(P)\leq(1+h)c_K(P)\leq(1+h)^2\Cstar.
\]
Lemma~\ref{lem:coercivity} therefore gives
$|\xi|+|\zeta|+\sigma_p+\sigma_r=O(h)$ and
$z_0-\TT=O(\sqrt h)$. Bounded derivatives of the relaxed
intersections and \eqref{eq:full-slack} place the points $p,-r$
within $O(h)$ of their zero-transverse formulas. The gauge sandwich
and \eqref{eq:hexagon-cost} also give
$Q-Q_0=O(h)$ and $S-S_0=O(h)$. Replacing $Q_0,S_0$ by $Q,S$ in
those formulas changes them by $O(h)$. Dividing $q$ by its actual
gauge~$Q$, and $-s$ by its actual gauge~$S$, now gives the first line
of \eqref{eq:actual-radial} with bounded $\alpha,\beta$.
These are actual boundary points by the definition of the gauge;
$Q,S\geq1$ follows because $q,s$ are actual extreme vertices.
\end{proof}

\section{Corner caps and the actual long-edge gauge}
\label{sec:caps}
There are two different uses of corner information in the proof. The
lower estimate may retain only necessary contacts, including at an
endpoint of the equality family. The centered upper enclosure must
contain every point of~$K$. Its relevant side normals, unlike the endpoint
lower normals, lie uniformly inside hexagon normal cones.

\begin{lemma}[Uniform exposure and bounded caps]\label{lem:caps}
For $u\in\{e_1,e_2,v\}$ and a sufficiently large fixed~$M$, let
\begin{equation}\label{eq:caps}
 U_u=\{a\in\mathbb R^2:u+ha\in K,\ |a|\leq M\},
 \qquad H_u(n)=\max_{a\in U_u}n\cdot a.
\end{equation}
The sets $U_u$ are nonempty, compact and convex, and $H_u$ is convex
with $|H_u(n)|\leq M|n|$. The constant~$M$ can be fixed uniformly so
that $\alpha,\beta\in U_{e_2}$ and so that all support points needed
for the centered construction below lie in the corresponding caps at
$v$ and~$e_1$.
\end{lemma}
\begin{proof}
The set properties follow from the definition, since $0\in U_u$.
For the support-point assertion first consider a compact set of normals
in the interior of the normal cone of~$\HH$ at a vertex~$u$. There is
$c>0$ such that, uniformly over those normals,
\begin{equation}\label{eq:exposure}
 n\cdot(u-w)\geq c|u-w|\qquad(w\in\HH).
\end{equation}
To see this, check the finitely many other vertices of~$\HH$: each
strict support difference is positive, uniformly on the compact normal
set. Take the minimum of their positive ratios and then use convex
combinations and the triangle inequality.

If $k$ maximizes $n\cdot k$ over~$K$, then $n\cdot k\geq n\cdot u$
and $w=k/(1+h)\in\HH$. Thus
\[
 0\leq n\cdot(u-w)
     \leq\frac h{1+h}\,n\cdot u=O(h).
\]
Equation~\eqref{eq:exposure} gives $|k-u|=O(h)$ uniformly. This
argument applies to every maximizing point, so it needs neither a unique
exposed point of~$K$ nor boundary differentiability.

For $b=z/2$ near $\TT/2$, put
\begin{equation}\label{eq:normal-families}
 A_t=(t-1,1),\qquad D_t=(t,-1).
\end{equation}
The normals $A_b$ and $D_b$ are strictly inside the normal cones at
$v$ and~$e_1$, respectively. Fix compact normal neighborhoods of these
families, still inside those cones, and fix their exposure bound first.
Choose $M$ larger than that bound and the bound for
$\alpha,\beta$ in Lemma~\ref{lem:radial}. With $M$ fixed, the
construction will have bounded corrections to its vertices. Its final
side normals, after positive rescaling, are $A_b+O(h)$ and
$D_b+O(h)$. Taking $h$ small after those corrections are fixed keeps
them in the chosen neighborhoods. Their maximizing points therefore
belong to $v+hU_v$ and $e_1+hU_{e_1}$, as required.
\end{proof}

At $Q=1$, the lower normal $A_Q=(0,1)$ exposes an entire edge of
$\HH$. We make no exposure claim for it. The lower estimate will use
only the necessary inequalities at points in the bounded caps. By
contrast, the centered upper construction uses $b=z/2>1$ with a fixed
positive margin. This distinction permits the same argument at equality
endpoints and under arbitrary relative perturbation scales.

\Needspace{10\baselineskip}
\begin{lemma}[True-gauge estimate]\label{lem:gauge}
Suppose $\HH\subset K\subset(1+h)\HH$ and let $f(t)=\NK(1,t)-1$.
On $[0,1]$,
\begin{equation}\label{eq:gauge-profile}
 -\frac h{1+h}\leq f(t)\leq0,
\end{equation}
and $f$ is convex. On every fixed compact subinterval of $(0,1)$ it
has Lipschitz constant $O(h)$. More generally, let $a$ range over a fixed
compact subinterval of $(0,\infty)$ and $t$ over a fixed compact subinterval
of $(0,1)$. For a fixed $B<\infty$, uniformly for $w=a(1,t)+u$ with
$|u|\leq Bh$,
\begin{equation}\label{eq:general-gauge}
 \NK(w)=w_x+a f(t)+O(h^2).
\end{equation}
In particular, for the points $p$ and $-r$ of Lemma~\ref{lem:radial},
\begin{equation}\label{eq:star-gauge}
 \begin{split}
 \NK(p)&=p_x+\frac z\ell f(S/z)+O(h^2),\\
 \NK(r)&=-r_x+\frac z\ell f(Q/z)+O(h^2).
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
On this interval $N_{\HH}(1,t)=1$, so
\eqref{eq:gauge-profile} follows from \eqref{eq:gauge-sandwich}.
Convexity follows by restricting the convex gauge to a line. On a compact
interior interval, bound its secant slopes using a larger fixed interior
interval. Its oscillation is $O(h)$ and the separation from the latter
interval's endpoints is fixed, giving the asserted Lipschitz bound.

For the general assertion, $w_x=a+O(h)$ is positive and
$w_y/w_x=t+O(h)$ lies in a fixed larger compact subinterval of $(0,1)$.
Homogeneity gives $\NK(w)=w_x[1+f(w_y/w_x)]$. The interior Lipschitz
estimate changes the argument to $t$ with error $O(h^2)$; replacing the
prefactor of $f$ by $a$ costs another $O(h^2)$ because $f=O(h)$.

The ratios $S/z,Q/z$ stay in a compact subinterval of $(0,1)$ because
the equality ratios range from $1/\TT$ to $\sqrt2/\TT$.
The formulas for $p$ and $-r$ follow from~\eqref{eq:actual-radial}
with $a=z/\ell$ and $t=S/z,Q/z$, respectively. Origin symmetry gives
$\NK(-r)=\NK(r)$.
\end{proof}

This uses the actual gauge of~$K$. It remains valid through any number of
contact changes, including infinitely many for a curved boundary.

\section{A lower comparison at the actual radial sum}
\label{sec:lower}
Fix an actual minimum $P=(p,q,r,s)$ and use the notation of
Lemma~\ref{lem:radial}. All quantities in the following expansions are
bounded uniformly, apart from the displayed powers of~$h$.

\begin{lemma}[Necessary cap inequalities]\label{lem:lower}
Set $b=z/2$ and
\begin{equation}\label{eq:weighted-point}
 c=\frac{Q\alpha+S\beta}{z}.
\end{equation}
Then $c\in U_{e_2}$ and
\begin{equation}\label{eq:lower-comparison}
 c_K(P)\geq J(z,c)-Ch^2,
\end{equation}
where
\begin{equation}\label{eq:common-cost}
 \begin{split}
 J(z,c)={}&G(z)
 +h\frac z{\ell^2}
       \bigl[2H_v(A_b)+2H_{e_1}(D_b)+c_x-2c_y\bigr]\\
 &\hspace{30mm}+\frac{2z}{\ell}f(1/2),\qquad \ell=z-1.
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
Write $p=p_0+hP_1$, where $p_0=(z/\ell,S/\ell)$.
For $a\in U_v$ and $d\in U_{e_1}$, the side inequalities of the actual
enclosure at $v+ha$ and $e_1+hd$ have nonnegative directed
determinants. Their first coefficients, respectively, are
\begin{align}
 A_Q\cdot P_1+\frac Q\ell A_Q\cdot\alpha
                      -\frac z\ell A_Q\cdot a,
 \label{eq:first-v}\\
 D_S\cdot P_1-\frac S\ell D_S\cdot\beta
                      -\frac z\ell D_S\cdot d.
 \label{eq:first-e}
\end{align}
For example the first determinant is
$\det(q-p,v+ha-p)$, with the vertices in counterclockwise order;
the second is $\det(p-s,e_1+hd-s)$. Their constant terms vanish.
Since $P_1,\alpha,\beta,a,d$ are bounded, their remaining terms are
uniformly $O(h^2)$ before division by~$h$.

Add the necessary inequalities and use $A_Q+D_S=(\ell,0)$.
Taking the maximum independently over $a$ and~$d$ gives a lower bound
for~$p_x$. Repeat at $-r$ after exchanging $(Q,\alpha)$ and
$(S,\beta)$. The resulting sum is
\begin{equation}\label{eq:star-lower}
 \begin{split}
 p_x-r_x\geq{}&\frac{2z}{\ell}
  +h\frac z{\ell^2}
    \bigl[H_v(A_Q)+H_v(A_S)
               +H_{e_1}(D_Q)+H_{e_1}(D_S)\bigr]\\
 &+\frac h{\ell^2}
       \bigl[Q(\alpha_x-2\alpha_y)
                +S(\beta_x-2\beta_y)\bigr]-Ch^2.
 \end{split}
\end{equation}
Each inequality was necessary for the actual polygon. There is no need
for a polygon obtained by intersecting just these relaxed contacts to be
feasible, or for the lower normals to expose single corners.

The point~$c$ in \eqref{eq:weighted-point} is a convex combination of
$\alpha,\beta$, with positive weights summing to one. Thus
$c\in U_{e_2}$ and
\begin{equation}\label{eq:actual-average}
 e_2+hc=\frac Qz(e_2+h\alpha)
                   +\frac Sz(e_2+h\beta)\in K.
\end{equation}
The weights are the actual radial gauges of the two vertices. They are
also exactly the weights in the radial term of \eqref{eq:star-lower}.
Convexity of the support functions and of~$f$ gives
\begin{align*}
 H_v(A_Q)+H_v(A_S)&\geq2H_v(A_b),\\
 H_{e_1}(D_Q)+H_{e_1}(D_S)&\geq2H_{e_1}(D_b),\\
 f(Q/z)+f(S/z)&\geq2f(1/2),\\
 Q(\alpha_x-2\alpha_y)+S(\beta_x-2\beta_y)
     &=z(c_x-2c_y).
\end{align*}
Add the exact radial cost $\NK(q)+\NK(s)=z$ to
\eqref{eq:star-lower} and use \eqref{eq:star-gauge}.
These four relations give \eqref{eq:lower-comparison}.
\end{proof}

The same~$z$ occurs in the baseline $G$, both support terms, the
true-gauge term and the weighted point~$c$. This is the central
comparison: replacing~$z$ by~$\TT$ in a first-order coefficient would
not in general preserve an $O(h^2)$ error when
$z-\TT=O(\sqrt h)$.

\section{A matching centered enclosure of the whole body}
\label{sec:upper}
We now construct a centered quadrilateral with the common cost
\eqref{eq:common-cost}, up to $O(h^2)$. The bounded cap inequalities
give its first-order construction. The remaining step is to establish
actual containment after the final repair, rather than containment of
only a selected set of contact points.

\begin{lemma}[Centered upper comparison]\label{lem:upper}
With $z,c$ from Lemma~\ref{lem:lower}, there is a genuine
origin-centered quadrilateral $C_K\supset K$ satisfying
\begin{equation}\label{eq:upper-comparison}
 c_K(C_K)\leq J(z,c)+Ch^2.
\end{equation}
\end{lemma}
\begin{proof}
Let
\[
 q_c=b(e_2+hc),\quad s_c=-q_c,\quad
 p_{c,0}=\left(\frac z\ell,\frac b\ell\right),
 \qquad b=z/2.
\]
By \eqref{eq:actual-average}, the radial vertices have total gauge
cost $2\NK(q_c)\leq2b=z$. Solve the system
\begin{equation}\label{eq:center-correction}
 \begin{split}
 A_b\cdot P_c&=\frac z\ell H_v(A_b)
                              -\frac b\ell A_b\cdot c,\\
 D_b\cdot P_c&=\frac z\ell H_{e_1}(D_b)
                              +\frac b\ell D_b\cdot c.
 \end{split}
\end{equation}
Its determinant is $-\ell$, bounded away from zero, so $P_c$ is
uniformly bounded once the cap radius~$M$ is fixed. Adding the two
equations gives
\begin{equation}\label{eq:matching-x}
 2(P_c)_x=\frac z{\ell^2}
     \bigl[2H_v(A_b)+2H_{e_1}(D_b)+c_x-2c_y\bigr].
\end{equation}

For a fixed sufficiently large~$D_0$, to be chosen below, set
\begin{equation}\label{eq:repaired-vertex}
 p_c=p_{c,0}+hP_c+D_0h^2e_1,
 \qquad C_K=\operatorname{conv}\{p_c,q_c,-p_c,-q_c\}.
\end{equation}
This is a genuine quadrilateral for small~$h$: its cyclic turns approach
the strictly positive turns of the centered member of
\eqref{eq:equality-family}.

First omit $D_0h^2e_1$. Applying the determinant expansions
\eqref{eq:first-v}--\eqref{eq:first-e} with
$Q=S=b$ and $\alpha=\beta=c$, the first coefficients for every
$a\in U_v$ and $d\in U_{e_1}$ become
\[
 \frac z\ell[H_v(A_b)-A_b\cdot a],\qquad
 \frac z\ell[H_{e_1}(D_b)-D_b\cdot d].
\]
Both are nonnegative. With~$M$ fixed, the determinant remainders are
bounded below by $-R_0h^2$ for one fixed~$R_0$.

Moving $p_c$ outward by $D_0h^2e_1$ changes the two determinants at a
point~$k$ exactly by
\begin{equation}\label{eq:repair-brackets}
 D_0h^2(q_{c,y}-k_y),\qquad
 D_0h^2(k_y+q_{c,y}),
\end{equation}
respectively. Choose $\varepsilon>0$ so that
$b-1\geq\varepsilon$ throughout the fixed radial neighborhood, and
let $b_{\max}$ bound~$b$ there. Because $|c_y|\leq M$ and
$|k_y|\leq1+h$ for every $k\in K$, each bracket in
\eqref{eq:repair-brackets} is at least
\[
 b-1-h(1+bM)
       \geq\varepsilon-h(1+b_{\max}M)
       \geq\varepsilon/2
\]
for sufficiently small~$h$. One fixed choice
$D_0\geq2R_0/\varepsilon$ therefore repairs the two relevant side
inequalities for \emph{every} point in the corresponding caps.

It remains to pass from those caps to all of~$K$. The raw outward
normals of these two final sides have baselines
$(z/\ell)A_b$ and $(z/\ell)D_b$ and changes
$O(h)+O(D_0h^2)$. Divide each normal by the positive factor $z/\ell$
before comparing it with the normal neighborhoods fixed in
Lemma~\ref{lem:caps}. This factor is bounded above and away from zero;
since $D_0$ is already fixed, the rescaled final normals are
$A_b+O(h)$ and $D_b+O(h)$. Shrink~$h$ so that they belong to those
neighborhoods. Positive rescaling does not change a support maximizer.
Lemma~\ref{lem:caps} now puts every maximizing point for each final
side in its corresponding cap. All points of that cap have already
passed the repaired side inequality, so the worst point of~$K$ passes
it. Origin symmetry gives the two opposite inequalities. Hence
$C_K\supset K$.

Finally apply the general estimate of Lemma~\ref{lem:gauge} to $p_c$
with $a=z/\ell$ and $t=1/2$, and use $\NK(-p_c)=\NK(p_c)$ and
\eqref{eq:matching-x}. Its displacement from the baseline is $O(h)$
because $P_c$ is uniformly bounded and $D_0$ is fixed. The outward repair
changes the total gauge cost by $O(h^2)$: the gauges have a common
Euclidean Lipschitz bound by $\NK\leq N_{\HH}$. With the radial
cost at most~$z$, this yields
\[
 \begin{split}
 c_K(C_K)
 &\leq z+\frac{2z}{\ell}+2h(P_c)_x
                  +\frac{2z}{\ell}f(1/2)+O(h^2)\\
 &=J(z,c)+O(h^2),
 \end{split}
\]
as claimed.
\end{proof}

The choices in this construction are sequential: equality neighborhoods;
hexagon coercivity bounds; centered normal neighborhoods and their
exposure bound; cap radius~$M$; bounded correction and determinant
remainder; repair constant~$D_0$; and finally sufficiently small~$h$.
In particular, the cap radius does not depend on a correction computed
from that same radius. None of these choices depends on the number of
faces, smoothness, contact choices or relative deformation scales of~$K$.

\section{Completion of the intrinsic estimate}
\label{sec:completion}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For every sufficiently small normalized sandwich, take an actual
$V(K)$-minimizer supplied by Lemma~\ref{lem:actual-minimum}. Pull it
back to the selected orientation and apply
Lemmas~\ref{lem:lower} and~\ref{lem:upper} at its actual $z,c$. They give
\[
 W(K)\leq c_K(C_K)\leq J(z,c)+Ch^2
                         \leq V(K)+C_0h^2.
\]
All constants are uniform, proving \eqref{eq:sandwich}. The opposite
inequality follows from the admissible classes defining~$V$ and~$W$.

Choose $\eta<h_0$. For $\delta(K)<\eta$, every sufficiently small
$h>\delta(K)$ admits an invertible linear map with
$\HH\subset AK\subset(1+h)\HH$: first choose an admissible factor
strictly below $1+h$ in the infimum \eqref{eq:distance}, then enlarge
the upper inclusion. Linear invariance and the normalized estimate give
$W(K)-V(K)\leq C_0h^2$. Let $h\downarrow\delta(K)$.
This also covers $\delta(K)=0$, without assuming attainment of the
distance infimum.
\end{proof}

The mechanism of the proof is an averaging comparison for the actual
body. The support functions average corner constraints, convexity of the
true long-edge gauge averages the costs of the non-radial vertices, and the weighted actual
point \eqref{eq:actual-average} supplies the radial direction for the
centered construction. Their agreement at the same radial sum makes the
quadratic error uniform. The all-body conclusion comes from this analytic
comparison and the final exposure argument, rather than from a contact
census or a numerical approximation to either minimum.

%% file: assurance.tex
\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The theorem gives a common quadratic upper bound for the centering gap of
every origin-symmetric planar convex body sufficiently near the affine-regular
hexagon, conditional on the two stated hexagon premises. It includes curved
boundaries and arbitrarily many faces, with no constraint on relative
perturbation scales. The constants and neighborhood are existential. The sharp
coefficient, effective values, exact perturbed minima, and the geometry of
extremal bodies remain separate questions. The argument does not assert
equality of the two indices or centeredness of unrestricted optimizers.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, with its organization and readability
companion~\cite{Readability}. The theorem retains provisional candidate status
conditional on the stated hexagon minimum and complete equality classification.
The written argument supplies the general compactness, localization, convexity
and containment steps. Exact finite programs check specified algebra and
geometric predicates; they do not mechanically prove these continuous steps
or re-certify the imported premises. The accompanying Public Research Assurance
Record maps the claim to its support and remaining assumptions. This protocol
is not external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, computation,
checking and exposition. ChatGPT (OpenAI) provided adversarial AI component
review of the precursor proof. Claude (Anthropic) provided adversarial AI
review of the manuscript and a separate exposition assessment. The report
records their actual scope and context, together with the subsequent
definition, terminology and attribution corrections.
Robert Barritz directed the work, commissioned checks and review, and retains
release and correction responsibility. No qualified human mathematical
examination or formal proof verification of this result is documented.

\paragraph{Tools and computational resources.}
Python and SymPy, using rational and symbolic arithmetic, check selected
determinant expansions, contact identities and containment-repair formulas.
Separately written reviewer programs check overlapping finite statements.
Floating-point optimization was exploratory and supplies no certified
minimum, effective constant or cutoff. Finite reproduction needs local Python
packages, but no solver, accelerator, network connection or external AI service.
Detailed dependency versions and execution records belong to the companion
report and support.

\paragraph{Reproducibility and supporting material.}
The article, sources and verification report are accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_ALL_BODY_QUADRATIC_SUPPORT_V1_20261105.zip}\\
\nolinkurl{report/PLANAR_ALL_BODY_QUADRATIC_VERIFICATION_REPORT_V1_20261105.pdf}.
\end{quote}
The support's \texttt{README.md} and \texttt{verify\_support.py} distinguish
file integrity, finite mathematical replay and exploratory diagnostics. They
identify the exact source premises, code, received reviews, evidence scope and
reproduction requirements. Hashes establish file identity, not correctness.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under CC0~1.0 Universal. Included
dependency materials, cited works and software retain their applicable rights.

\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved, with substantive
corrections linked to the versions they affect under the response process
recorded in the support.